\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}
\usepackage[T1]{fontenc}
\usepackage{mathpazo}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage{cleveref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\aliasthm}[3]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \crefname{#1}{#2}{#3}%
  \Crefname{#1}{#2}{#3}%
}

\aliasthm{lemma}{Lemma}{Lemmas}
\aliasthm{proposition}{Proposition}{Propositions}
\aliasthm{corollary}{Corollary}{Corollaries}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\e}[1]{e(#1)}
\newcommand{\tr}{\operatorname{tr}}

\title{A Universal Wiener--Wintner Theorem Along Sparse Random Subsequences}
\author{Chao Zhang}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove a universal Wiener--Wintner theorem for independently sampled integers. Let $a_1<a_2<\cdots$ be the selected times, and assume that the selection probabilities $p_n$ are eventually nonincreasing and satisfy $\sum_{n\leq N}p_n\gtrsim N^{1/3+\delta}$ for some $\delta>0$ and all sufficiently large $N$. There is a single probability-one event of selector realizations such that, for every realization in this event, every probability-preserving system, and every $f\in L^2$, there is a conull set on which
\[
 \frac1K\sum_{k=1}^K f(T^{a_k}x)e^{2\pi i a_k\theta}
 \longrightarrow W_\theta f(x)
 \qquad\text{for every }\theta\in\mathbb T,
\]
where $W_\theta f$ is the classical Wiener--Wintner limit. For $p_n=n^{-\alpha}$, the result covers $0<\alpha<2/3$, including the exact quadratic growth $a_K\sim K^2/4$ at $\alpha=1/2$ and superquadratic growth for $\alpha>1/2$. It also covers $p_n=n^{-2/3}(\log n)^b$ when $b>3$, and $p_n=(\log n)^a/\sqrt n$ for every real $a$. We prove a quantitative recurrence bound and obtain a uniform Schatten $4$-norm estimate for the latter logarithmic laws. The associated dyadic bound is summable when $a>1$; a diagonal lower bound shows why this trace estimate alone does not reach $a=1$, while the signed Gram-form estimate still yields convergence for every real $a$. Finally, we describe the Catalan-number tree contours that arise in higher trace moments with fixed phase and cutoff labels.
\end{abstract}


\section{Introduction}\label{sec:intro}

Write $\T=\mathbb R/\mathbb Z$ and $e(t)=\exp(2\pi i t)$. Let $(X,\mathcal A,\mu,T)$ be a probability-preserving system. The Wiener--Wintner theorem \cite{WW41} (see also \cite[Theorem~21.5]{EFHN15}) asserts that for every $f\in L^1(X,\mu)$ there is a conull set on which the limits
\begin{equation}\label{eq:WWlimit}
 W_\theta f(x):=\lim_{N\to\infty}\frac1N\sum_{n=1}^N f(T^nx)\e{n\theta}
\end{equation}
exist for all $\theta\in\T$. We ask when a single random set of times preserves these limits for every system and every $L^2$ function.

Let $(\xi_n)_{n\geq1}$ be independent Bernoulli variables with $\mathbb P(\xi_n=1)=p_n$. Write
\[
 P_N=\sum_{n=1}^N p_n,\qquad
 R_N(\omega)=\sum_{n=1}^N\xi_n(\omega),\qquad
 Y_n=\xi_n-p_n.
\]
On the event of infinitely many selections, let $a_1(\omega)<a_2(\omega)<\cdots$ enumerate the integers $n$ with $\xi_n(\omega)=1$.

\begin{theorem}[Universal Wiener--Wintner convergence]\label{thm:universal}
Assume $(p_n)$ is eventually positive and nonincreasing and that $P_N\geq cN^{1/3+\delta}$ for some $c,\delta>0$ and all sufficiently large $N$. There exists a set $\Omega_0$ of selector realizations of probability one with the following property. For every $\omega\in\Omega_0$, every probability-preserving system $(X,\mathcal A,\mu,T)$, and every $f\in L^2(X,\mu)$, there is a conull set $X_{\omega,T,f}$ such that for every $x\in X_{\omega,T,f}$ and every $\theta\in\T$,
\begin{equation}\label{eq:mainlimit}
 \lim_{K\to\infty}\frac1K\sum_{k=1}^K
 f(T^{a_k(\omega)}x)\e{a_k(\omega)\theta}=W_\theta f(x).
\end{equation}
\end{theorem}

The set $\Omega_0$ depends only on the law of the selectors. The system need not be ergodic or invertible. The theorem applies, in particular, to eventually nonincreasing probabilities of the form
\begin{equation}\label{eq:regvar-law}
 p_n=n^{-\alpha}\ell(n),\qquad 0<\alpha<2/3,
\end{equation}
where $\ell$ is positive, measurable, and slowly varying, meaning that $\ell(cx)/\ell(x)\to1$ for each $c>0$. Here and below the sampling law may be specified for all sufficiently large $n$. For pure powers, \Cref{prop:growth} gives
\[
 a_K\sim\big((1-\alpha)K\big)^{1/(1-\alpha)}
 \qquad\text{almost surely}.
\]
Thus $p_n=n^{-1/2}$ gives $a_K\sim K^2/4$, and exponents $1/2<\alpha<2/3$ give growth powers strictly between $2$ and $3$. The theorem also covers the logarithmic square-root laws
\begin{equation}\label{eq:pn}
 p_n=\frac{(\log n)^a}{\sqrt n},\qquad a\in\mathbb R,
\end{equation}
including an additional factor $(\log\log n)^b$ for any $b\in\mathbb R$.

\Cref{cor:boundary-law} also covers $p_n=n^{-2/3}(\log n)^b$ with $b>3$. For these laws the selected times grow cubically up to a logarithmic factor, with the precise asymptotic given in \Cref{prop:growth}.

Bourgain initiated the study of pointwise ergodic theorems for random subsequences. His unmodulated theorem includes probabilities of order $n^{-1}(\log\log n)^B$ for sufficiently large $B$ \cite[Proposition~8.2]{Bourgain88}. Applying an unmodulated theorem to the product of $T$ with a circle rotation gives convergence for each fixed frequency. The simultaneous assertion in \eqref{eq:mainlimit} requires a conull set for the entire frequency circle.

Krause and Zorin-Kranich \cite[Theorem~1.4 and Remark~1.5]{KZ17} considered $p_n=n^{-\alpha}$ for $0<\alpha<1/2$. They proved convergence to zero uniformly over prescribed approximable families of weights on the subsequence index, for $L^1$ functions orthogonal to the invariant factor. They also treated general $L^1$ functions when the weights have uniformly vanishing Ces\`aro averages. In \eqref{eq:mainlimit}, the weight at index $k$ is $e(a_k(\omega)\theta)$, so the family indexed by $\theta$ depends on the selector realization. For random maximally modulated singular integrals, Krause and Lacey \cite{KL18} obtained bounds under a restriction on the Minkowski dimension of the frequency set.

In the unmodulated $L^1$ setting, LaVictoire \cite[Theorem~1.1]{LaVictoire09} proved universal convergence for $p_n=n^{-\alpha}$ with $0<\alpha<1/2$. Burstein, Catani, and Krause \cite[Theorem~1.2]{BCK26} reached the quadratic case $p_n=n^{-1/2}$ by sampling quadratic forms. They also discussed the possibility of extending their unmodulated $L^1$ argument to $1/2<\alpha<2/3$. \Cref{thm:universal} gives the classical Wiener--Wintner limits for $L^2$ inputs throughout this range, with the same exceptional set for all frequencies.

For the proof we subtract the deterministic averages formed with the means $p_n$. Abel summation identifies their limits with \eqref{eq:WWlimit}. The main step is to control the centered averages uniformly in both the frequency and the upper endpoint of the sum. In \Cref{prop:signed} we estimate an $\ell^2$-to-$\ell^1$ norm by retaining the off-diagonal terms of a Gram form. Sampling about $N^{1/3}$ rows makes it possible to take a union bound over frequency, cutoff, and dual coefficients. Conditional on the selector support, the Hanson--Wright inequality gives the required bound for the signed form. Transference and summation over dyadic scales then give a probability-one selector event on which the centered averages vanish uniformly in $\theta$.

The same finite matrices yield a uniform Schatten $4$-norm estimate for \eqref{eq:pn} when $a>0$. For this estimate, the differences among a sample of about $(\log N)^2$ rows define a graph on the high-index part of the symmetrized selector support. With high probability this graph is a forest. The sign products on its edges are independent. The resulting $L^2$ maximal bound is summable for $a>1$. At $a=1$, the diagonal alone makes the trace-based bound nonsummable over dyadic scales. The signed estimate yields \eqref{eq:mainlimit} for all the logarithmic laws in \eqref{eq:pn}.

Section~\ref{sec:gram-main} proves the signed estimate. Section~\ref{sec:dynamical} transfers it to probability-preserving systems and derives the summability criterion used at the boundary power. Section~\ref{sec:applications} gives the growth asymptotics and a quantitative recurrence bound. Sections~\ref{sec:outlook} and~\ref{sec:highercycles} treat the Schatten $4$-norm and the fixed-label expansion of higher trace moments.

\section{The signed Gram-form estimate}\label{sec:gram-main}
\subsection{Finite-block operators}\label{sec:gram}

For an integer $N\geq2$, let $I_N=\{1,\ldots,N\}$ and $J_N=\{1,\ldots,3N\}$. A cutoff field is a map $M:I_N\to\{N,\ldots,2N\}$, and a phase field is a map $\vartheta:I_N\to\T$. For $z\in\mathbb C^{2N}$ define $T_{M,\vartheta}(z):\ell^2(J_N)\to\ell^2(I_N)$ by
\begin{equation}\label{eq:Tdef}
 (T_{M,\vartheta}(z)g)(x)=
 \sum_{n=1}^{M(x)}z_n\e{n\vartheta(x)}g(x+n),
 \qquad x\in I_N.
\end{equation}
All finite-dimensional $\ell^p$ norms use counting measure. When $z$ is an infinite sequence, $T_{M,\vartheta}(z)$ uses its first $2N$ coordinates. Write $G_{M,\vartheta}(z)=T_{M,\vartheta}(z)T_{M,\vartheta}(z)^*$ for the Gram matrix. For $x<y$, put $h=y-x$ and $L_{xy}=\max\{0,\min(M(x)-h,M(y))\}$. The common input coordinates in the two rows give
\begin{equation}\label{eq:gramentry}
 G_{M,\vartheta}(z)(x,y)=
 \e{h\vartheta(x)}
 \sum_{n=1}^{L_{xy}}z_{n+h}\overline{z_n}\e{n(\vartheta(x)-\vartheta(y))}.
\end{equation}
For $x>y$ the entries follow by Hermitian symmetry, and
\begin{equation}\label{eq:diag}
 G_{M,\vartheta}(z)(x,x)=\sum_{n=1}^{M(x)}|z_n|^2.
\end{equation}

We use the same symmetrization for both Gram-matrix estimates. Let $\xi'$ be an independent copy of $\xi$ and set $Z_n=\xi_n-\xi'_n$. Since $\mathbb E[Z\mid\xi]=Y$, Jensen's inequality gives
\begin{equation}\label{eq:symmetrize}
 \mathbb E F(Y)\leq \mathbb E F(Z)
\end{equation}
for convex functions $F$ of the finite selector vector. The law of $Z$ is that of $(\eta_n\epsilon_n)_n$, where the $\eta_n$ are independent Bernoulli variables with means
\begin{equation}\label{eq:qn}
 q_n=2p_n(1-p_n)\leq 2p_n
\end{equation}
and the $\epsilon_n$ are independent Rademacher variables, independent of the $\eta_n$. In particular, the signs remain independent after conditioning on the support.

\subsection{The annular estimate}\label{sec:signed}

Write $z_n^{(N)}=z_n\mathbf 1_{\{N<n\leq 2N\}}$ and set
\begin{equation}\label{eq:mixed-norm}
 K_N(z)=\sup_{M,\vartheta}
 \|T_{M,\vartheta}(z^{(N)})\|_{\ell^2(J_N)\to\ell^1(I_N)} .
\end{equation}
The cutoff field has finitely many choices, and the operator norm is continuous on the phase torus. Thus the supremum is measurable.

\begin{proposition}[Annular mixed-norm estimate]\label{prop:signed}
Let $(\xi_n)$ be independent Bernoulli variables with arbitrary means $p_n\in[0,1]$. For $N\geq 2$ put $L=\log N$ and $\rho_N=2\max_{N<n\leq 2N}p_n$. There is an absolute constant $C$ such that
\begin{equation}\label{eq:signed-moment}
 \frac{\mathbb E K_N(Y)^2}{N^2}
 \leq C\big(\rho_N N^{1/3}L+N^{-1/3}L^2\big).
\end{equation}
\end{proposition}

\begin{proof}
The map $z\mapsto K_N(z)^2$ is convex because it is the square of a supremum of nonnegative convex functions. By \eqref{eq:symmetrize}, it suffices to bound $\mathbb E K_N(Z)^2$. Let $S_{\rm ann}=\{n:N<n\leq 2N,\ \eta_n=1\}$. The inclusion probabilities in $S_{\rm ann}$ are at most $\rho_N$. Duality for $\ell^1(I_N)$ gives
\[
 K_N(Z)^2
 =\sup_{M,\vartheta,\,|u_x|=1}
 \sum_{x,y\in I_N}\overline{u_x}\,G_{M,\vartheta}(Z^{(N)})(x,y)\,u_y.
\]
By \eqref{eq:diag}, the diagonal sum is at most $N|S_{\rm ann}|$. For $\mathcal{R}\subseteq I_N$, let $C_{\mathcal{R}}$ be the supremum of the absolute value of the sum over distinct $x,y\in \mathcal{R}$, with the labels $M(x)$, $\vartheta(x)$, and $u_x$ free on $\mathcal{R}$. The supremum for the full off-diagonal sum is then $C_{I_N}$.

Take $m=\lceil N^{1/3}\rceil$ and form $\mathcal{R}$ by including each row independently with probability $m/N$, independently of $Z$. For a fixed full label assignment $\lambda$, let $Q_\lambda(A)$ denote its off-diagonal sum over the ordered pairs of distinct rows in $A\subseteq I_N$. Independence of the row indicators gives
\[
 \mathbb E_{\mathcal{R}}Q_\lambda(\mathcal{R})
 =\left(\frac mN\right)^2Q_\lambda(I_N).
\]
Consequently,
\[
 |Q_\lambda(I_N)|
 \leq\left(\frac Nm\right)^2
       \mathbb E_{\mathcal{R}}|Q_\lambda(\mathcal{R})|
 \leq\left(\frac Nm\right)^2
       \mathbb E_{\mathcal{R}}C_{\mathcal{R}},
\]
since the restriction of $\lambda$ to $\mathcal{R}$ is an admissible assignment in the definition of $C_{\mathcal{R}}$. Taking the supremum over full assignments gives
\begin{equation}\label{eq:signed-unbiased}
 \frac{C_{I_N}}{N^2}\leq\frac{\mathbb E_{\mathcal{R}} C_{\mathcal{R}}}{m^2}.
\end{equation}

For $h>0$ write $r_{\mathcal{R}}(h)=|\{x:x,x+h\in \mathcal{R}\}|$. With probability $1-O(N^{-20})$ the sample satisfies $|\mathcal{R}|\leq 2m$ and $\max_h r_{\mathcal{R}}(h)\leq C$. The size estimate follows from the Chernoff bound. For each $h$, the pairs $(x,x+h)$ lie on disjoint paths in residue classes modulo $h$. Taking alternate edges on each path divides the pairs into two matchings. In either matching the pair inclusion indicators are independent, and their count has mean at most $m^2/N=O(N^{-1/3})$. By the factorial moment bound, the probability that this count is at least a fixed integer $k$ is at most $(m^2/N)^k/k!$. A union bound over the two matchings and $1\leq h<N$ with $k$ sufficiently large gives the claimed estimate. For every $\mathcal{R}$ one has $C_{\mathcal{R}}\leq N^3$, since there are at most $N^2$ row pairs and at most $N$ terms per entry.

Fix a sample satisfying these bounds and condition on $S_{\rm ann}$. For each fixed choice of labels put $w_x(s)=\mathbf 1_{\{s\leq M(x)\}}\e{s\vartheta(x)}$. In the off-diagonal form, a contribution from selectors $s,t$ in rows $x,y$ requires $x+s=y+t$ and $x\ne y$. Thus $s\ne t$, and the form can be written as $\epsilon^{\mathsf T}A\epsilon$, with $A$ real symmetric and with zero diagonal. For $s\ne t$ the entry $A_{st}$ is the real part of
\[
 \sum_{\substack{x,y\in \mathcal{R}\\x+s=y+t}}
 \overline{u_x}u_y\,w_x(s)\overline{w_y(t)}.
\]
The complex coefficient matrix is Hermitian, so its imaginary part cancels on real sign vectors. Each coefficient has modulus at most $r_{\mathcal{R}}(|s-t|)$. The Frobenius norm and the operator norm of $A$ therefore satisfy
\begin{align*}
 \|A\|_{\mathrm F}^2&\leq V^2:=
 \sum_{\substack{s,t\in S_{\rm ann}\\s\ne t}}r_{\mathcal{R}}(|s-t|)^2,\\
 \|A\|_{\rm op}&\leq U:=
 \max_{N<s\leq 2N}\sum_{\substack{t\in S_{\rm ann}\\t\ne s}}r_{\mathcal{R}}(|s-t|).
\end{align*}
The second inequality uses the absolute row sums. Both bounds hold for all labels on the same row set and support.

For each $h$ there are at most $2N$ ordered selector pairs at distance $h$. Independence of the two distinct support indicators in each pair and the identity $\sum_h r_{\mathcal{R}}(h)=\binom{|\mathcal{R}|}{2}$ give
\[
 \mathbb E_S V^2\leq 2N\rho_N^2\sum_h r_{\mathcal{R}}(h)^2
 \leq C N\rho_N^2 m^2 .
\]
For each fixed $s$, the sum defining $U$ has independent summands bounded by $C$, mean at most $C\rho_Nm^2$, and variance at most a constant times the mean. Bernstein's inequality and a union bound over $s$ give
\[
 \mathbb P_S\big(U>C(\rho_Nm^2+L+v)\big)\leq e^{-v}
 \qquad(v\geq0).
\]
Integration yields $\mathbb E_S U\leq C(\rho_Nm^2+L)$.

Fix $\mathcal{R}$ and $S_{\rm ann}$ once more. Take $N^{-8}$-nets for $\vartheta(x)$ and the argument of $u_x$ at each sampled row, and include every integer cutoff. Since $|\mathcal{R}|\leq2m$, the number of assignments is at most $\exp(C_0mL)$. Each summand in the form changes by $O(N^{-7})$ on rounding, as the time indices are at most $2N$. The rounding error for the entire form is $O(N^{-4})$.

At a fixed assignment the conditional mean of the form is zero because $A$ has zero diagonal. The Hanson--Wright inequality \cite[Theorem~1.1]{RV13} therefore gives, for $t>0$,
\[
 \mathbb P_\epsilon\big(|\epsilon^{\mathsf T}A\epsilon|>
 C(V\sqrt t+Ut)\big)\leq 2e^{-t}.
\]
With $t=C_0mL+v$, the union bound controls all net assignments with exceptional probability at most $2e^{-v}$. Including the rounding error and integrating in $v$ gives
\[
 \mathbb E_\epsilon C_{\mathcal{R}}\leq C\big(V\sqrt{mL}+UmL+N^{-4}\big).
\]
The supremum therefore includes label choices made after observing the signs.

Average over the support and the rows. Use $\mathbb E_S V\leq(\mathbb E_S V^2)^{1/2}$, the bound on $\mathbb E_S U$, and $C_{\mathcal{R}}\leq N^3$ on the exceptional row event. By \eqref{eq:signed-unbiased} and $N\mathbb E|S_{\rm ann}|\leq N^2\rho_N$,
\[
 \frac{\mathbb E K_N(Y)^2}{N^2}
 \leq
 C\left(\rho_N+\rho_N\sqrt{\frac{NL}{m}}+
        \rho_N mL+\frac{L^2}{m}+N^{-4}\right).
\]
Substituting $m=\lceil N^{1/3}\rceil$ proves \eqref{eq:signed-moment}. The constant can be enlarged to cover the finitely many small $N$.
\end{proof}

\section{Transference and convergence}\label{sec:dynamical}
\subsection{A finite-block transference lemma}\label{sec:maximal}

For $r\in\{1,2\}$ define
\[
 B_{N,r}(z)=\sup_{M,\vartheta}
 \|T_{M,\vartheta}(z)\|_{\ell^2(J_N)\to\ell^r(I_N)} .
\]
The signed estimate concerns $B_{N,1}(Y^{(N)})=K_N(Y)$. We will use $B_{N,2}(Y)$ in Section~\ref{sec:outlook}.

\begin{lemma}[Transference]\label{lem:transference}
Let $z\in\mathbb C^{2N}$, let $(X,\mathcal A,\mu,T)$ be a probability-preserving system, and let $f\in L^2(X,\mu)$. Set
\[
 \mathcal D_N(z;f)(x)=\max_{N\leq M\leq2N}\sup_{\theta\in\T}
 \left|\sum_{n=1}^M z_n\e{n\theta}f(T^nx)\right|,
\]
where the maximum is over integer cutoffs. For $r\in\{1,2\}$,
\begin{equation}\label{eq:transferred}
 \|\mathcal D_N(z;f)\|_{L^r(X)}
 \leq \sqrt{3}\,N^{1/2-1/r}B_{N,r}(z)\|f\|_{L^2(X)}.
\end{equation}
\end{lemma}

\begin{proof}
Continuity in $\theta$ allows the supremum to be taken over a countable dense subset of $\T$, so $\mathcal D_N(z;f)$ is measurable. For $y\in X$, set $g_y(j)=f(T^jy)$ on $J_N$. The cutoff and frequency may be chosen independently at each row. Therefore
\[
 \sum_{i=1}^N \mathcal D_N(z;f)(T^iy)^r
 \leq B_{N,r}(z)^r\|g_y\|_{\ell^2(J_N)}^r .
\]
Integrating in $y$ gives $N\|\mathcal D_N(z;f)\|_r^r$ on the left by measure preservation. On the right,
\[
 \int_X\|g_y\|_{\ell^2(J_N)}^r\,d\mu(y)
 \leq\left(\int_X\|g_y\|_{\ell^2(J_N)}^2\,d\mu(y)\right)^{r/2}
 =(3N)^{r/2}\|f\|_2^r,
\]
by H\"older's inequality and measure preservation. Taking the $r$th root gives \eqref{eq:transferred}.
\end{proof}

For $P_N>0$, write
\[
 D_N^{\rm ann}f=\mathcal D_N(Y^{(N)};f),\qquad
 \Lambda_N=\frac{K_N(Y)}{\sqrt N\,P_N}.
\]
Applying \eqref{eq:transferred} with $r=1$ yields
\begin{equation}\label{eq:annular-maximal}
 \left\|\frac{D_N^{\rm ann} f}{P_N}\right\|_{L^1(X)}
 \leq \sqrt{3}\,\Lambda_N\|f\|_{L^2(X)} .
\end{equation}

\subsection{The deterministic averages}\label{sec:weightedWW}

\begin{lemma}[Abel summation]\label{lem:abel}
Assume $(p_n)$ is eventually positive and nonincreasing with $P_N\to\infty$. If a complex sequence $(b_n)$ has Ces\`aro limit $b$, then
\[
 \frac1{P_N}\sum_{n=1}^N p_n b_n\longrightarrow b.
\]
\end{lemma}

\begin{proof}
Finite changes in the weights alter both the numerator and the denominator by bounded amounts. We may thus take the weights to be positive and nonincreasing throughout. Set $E_n=\sum_{k=1}^n(b_k-b)$, so $E_n=o(n)$. Abel summation gives
\[
 \sum_{n=1}^N p_n(b_n-b)=p_NE_N+\sum_{n=1}^{N-1}(p_n-p_{n+1})E_n.
\]
Given $\varepsilon>0$, one has $|E_n|\leq\varepsilon n$ for all sufficiently large $n$. Since
\[
 Np_N+\sum_{n=1}^{N-1}n(p_n-p_{n+1})=P_N,
\]
the absolute value of the centered weighted sum is at most $\varepsilon P_N+O(1)$. Divide by $P_N$ and let $\varepsilon\downarrow0$.
\end{proof}

\begin{corollary}\label{cor:weightedWW}
Under the hypotheses on $(p_n)$ in \Cref{lem:abel}, for every probability-preserving system and every $f\in L^2(X,\mu)$ there is a conull set on which
\begin{equation}\label{eq:weightedWW}
 \lim_{N\to\infty}\frac1{P_N}\sum_{n=1}^N p_nf(T^nx)\e{n\theta}=W_\theta f(x)
 \qquad\text{for all }\theta\in\T .
\end{equation}
\end{corollary}

\begin{proof}
On the conull set given by the classical Wiener--Wintner theorem, apply \Cref{lem:abel} to $b_n=f(T^nx)\e{n\theta}$ for every $\theta$. The same set works for all frequencies.
\end{proof}

\subsection{Dyadic summation}\label{sec:mainproof}

Whenever $P_N\to\infty$, the selector counts satisfy
\begin{equation}\label{eq:SLLN}
 R_N/P_N\longrightarrow 1\qquad\text{almost surely}.
\end{equation}
Indeed, after $P_{n-1}$ becomes positive,
\[
 \frac{\operatorname{Var}(\xi_n)}{P_n^2}
 \leq\frac{p_n}{P_n^2}
 \leq\frac1{P_{n-1}}-\frac1{P_n}.
\]
The variances of $(\xi_n-p_n)/P_n$ are summable. Kolmogorov's convergence theorem and Kronecker's lemma give \eqref{eq:SLLN}.

\begin{lemma}[Summable annular bounds]\label{lem:annular-convergence}
Assume $(p_n)$ is eventually positive and nonincreasing with $P_N\to\infty$. Fix a selector realization satisfying \eqref{eq:SLLN} and $\sum_j\Lambda_{2^j}<\infty$, where the sum starts at a scale with $P_{2^j}>0$. Then \eqref{eq:mainlimit} holds on that realization for every probability-preserving system and every $f\in L^2$, on a conull set common to all frequencies.
\end{lemma}

\begin{proof}
Fix a system and $f\in L^2(X,\mu)$. By \eqref{eq:annular-maximal} and Tonelli's theorem, $\sum_j D_{2^j}^{\rm ann}f(x)/P_{2^j}<\infty$ for almost every $x$. Split the sum up to $M$ into a finite initial segment, completed dyadic intervals, and a final partial interval. The contribution of the interval starting at $2^j<M$ is bounded, after normalization and taking the frequency supremum, by
\[
 \frac{P_{2^j}}{P_M}\frac{D_{2^j}^{\rm ann}f(x)}{P_{2^j}}.
\]
The weights $P_{2^j}/P_M$ are at most one and tend to zero for fixed $j$. The finite initial segment tends to zero after normalization. Dominated convergence for the series gives
\begin{equation}\label{eq:centeredvanish}
 \lim_{M\to\infty}\sup_{\theta\in\T}
 \left|\frac1{P_M}\sum_{n=1}^M
     Y_n(\omega)f(T^nx)\e{n\theta}\right|=0
 \qquad\text{for almost every }x .
\end{equation}

On the intersection with the conull set in \Cref{cor:weightedWW}, the corresponding sums with $\xi_n(\omega)$ in place of $Y_n(\omega)$ converge to $W_\theta f(x)$ for every $\theta$. Since $a_K(\omega)$ is the $K$th selected index, the selector count satisfies the exact identity
\[
 R_{a_K(\omega)}(\omega)=K.
\]
Thus \eqref{eq:SLLN}, applied along $N=a_K(\omega)$, gives
\[
 \frac{K}{P_{a_K(\omega)}}
 =\frac{R_{a_K(\omega)}(\omega)}{P_{a_K(\omega)}}
 \longrightarrow1.
\]
Taking $M=a_K(\omega)$ leaves exactly the first $K$ selected terms, and this normalization yields \eqref{eq:mainlimit}.
\end{proof}

\begin{proposition}[A sufficient summability condition]\label{prop:dyadic-criterion}
Let $(p_n)$ be eventually positive and nonincreasing with $P_N\to\infty$. With $\rho_N=2\max_{N<n\leq2N}p_n$, assume that
\begin{equation}\label{eq:dyadic-criterion}
 \sum_{\substack{N=2^j\\ j\geq j_0}}
 \frac{\sqrt N}{P_N}
 \big(\rho_N N^{1/3}\log N+N^{-1/3}(\log N)^2\big)^{1/2}<\infty
\end{equation}
for some $j_0$ such that $P_{2^{j_0}}>0$. Then the conclusion of \Cref{thm:universal} holds on a single probability-one selector event.
\end{proposition}

\begin{proof}
By \Cref{prop:signed},
\begin{equation}\label{eq:signed-normalized}
 \mathbb E\Lambda_N^2
 \leq C\frac{N}{P_N^2}
    \big(\rho_N N^{1/3}\log N+N^{-1/3}(\log N)^2\big).
\end{equation}
Cauchy--Schwarz gives $\mathbb E\Lambda_N\leq(\mathbb E\Lambda_N^2)^{1/2}$. Thus \eqref{eq:dyadic-criterion} gives $\sum_j\mathbb E\Lambda_{2^j}<\infty$, and Tonelli's theorem gives $\sum_j\Lambda_{2^j}<\infty$ almost surely. Intersect this event with \eqref{eq:SLLN} and apply \Cref{lem:annular-convergence}. The resulting selector event is independent of the system and of $f$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:universal}]
If $(p_n)$ is nonincreasing from $n_0$ onward, then
\[
 (N-n_0+1)\max_{N<n\leq2N} p_n\leq P_N \qquad (N\geq n_0).
\]
For large $N$, this gives $\rho_N\leq C P_N/N$. The square of the summand in \eqref{eq:dyadic-criterion} is thus bounded by
\[
 C\left(\frac{N^{1/3}\log N}{P_N}
       +\left(\frac{N^{1/3}\log N}{P_N}\right)^2\right).
\]
The lower bound on $P_N$ thus bounds the summand by $C N^{-\delta/2}\sqrt{\log N}$ for large $N$. This is summable on $N=2^j$, so \Cref{prop:dyadic-criterion} applies.
\end{proof}

For $p_n=n^{-\alpha}\ell(n)$ with a positive measurable slowly varying factor $\ell$ and $0<\alpha<1$, Karamata's theorem \cite[Theorem~1.5.11]{BGT87} and sum--integral comparison give
\begin{equation}\label{eq:regvar-mean}
 P_N\sim\frac{N^{1-\alpha}\ell(N)}{1-\alpha}.
\end{equation}
If $\alpha<2/3$, then $\ell(N)=N^{o(1)}$ and \eqref{eq:regvar-mean} give the lower bound on $P_N$ in \Cref{thm:universal}. For eventually nonincreasing laws, $\rho_N\asymp N^{-\alpha}\ell(N)$, so \eqref{eq:signed-normalized} yields
\begin{equation}\label{eq:regular-variance}
 \mathbb E\Lambda_N^2\leq C_{\alpha,\ell}\left(
 N^{\alpha-2/3}\frac{\log N}{\ell(N)}+
 N^{2\alpha-4/3}\frac{(\log N)^2}{\ell(N)^2}
 \right).
\end{equation}
When $\alpha<2/3$, the square root of this bound is summable on dyadic scales. At $\alpha=2/3$, summability can instead come from the slowly varying factor.

\begin{corollary}[A logarithmic factor at $\alpha=2/3$]\label{cor:boundary-law}
Let the independent selectors have probabilities
\begin{equation}\label{eq:boundary-law}
 p_n=n^{-2/3}(\log n)^b,\qquad b>3,
\end{equation}
for all sufficiently large $n$. Then the conclusion of \Cref{thm:universal} holds on a single probability-one selector event.
\end{corollary}

\begin{proof}
The probabilities are eventually positive and nonincreasing. By \eqref{eq:regvar-mean}, $P_N\sim 3N^{1/3}(\log N)^b$, and $\rho_N\asymp N^{-2/3}(\log N)^b$. Writing $L=\log N$, we bound the summand in \eqref{eq:dyadic-criterion} by
\[
 C L^{-b}\big(L^{b+1}+L^2\big)^{1/2}
 \leq C\big(L^{(1-b)/2}+L^{1-b}\big).
\]
On $N=2^j$, this is $O(j^{(1-b)/2}+j^{1-b})$. Both exponents are less than $-1$ when $b>3$, so \Cref{prop:dyadic-criterion} applies.
\end{proof}

\section{Growth and recurrence}\label{sec:applications}
\subsection{Growth of the selected times}\label{sec:growth}

\begin{proposition}\label{prop:growth}
Assume $p_n=n^{-\alpha}\ell(n)$ for all sufficiently large $n$, where $0<\alpha<1$ and $\ell$ is positive, measurable, and slowly varying. Then almost surely
\begin{equation}\label{eq:growth-regvar}
 K\sim\frac{a_K^{1-\alpha}\ell(a_K)}{1-\alpha},
 \qquad a_K=K^{1/(1-\alpha)+o(1)}.
\end{equation}
If $p_n=n^{-\alpha}$ for all sufficiently large $n$, then $a_K\sim((1-\alpha)K)^{1/(1-\alpha)}$. For the logarithmic law \eqref{eq:pn}, with any $a\in\mathbb R$,
\begin{equation}\label{eq:growth}
 a_K\sim\frac{K^2}{2^{2a+2}(\log K)^{2a}}.
\end{equation}
For the boundary law \eqref{eq:boundary-law},
\begin{equation}\label{eq:growth-boundary}
 a_K\sim\frac{K^3}{3^{3b+3}(\log K)^{3b}}.
\end{equation}
\end{proposition}

\begin{proof}
Since $R_{a_K}=K$, \eqref{eq:SLLN} and \eqref{eq:regvar-mean} give the first equivalence in \eqref{eq:growth-regvar}. Taking logarithms and using $\log\ell(a_K)=o(\log a_K)$ gives the power of $K$. For pure powers, direct inversion gives the stated asymptotic. For \eqref{eq:pn}, substitute $\log a_K\sim2\log K$ into $K\sim2\sqrt{a_K}(\log a_K)^a$ to obtain \eqref{eq:growth}. For \eqref{eq:boundary-law}, use $\log a_K\sim3\log K$ in $K\sim3a_K^{1/3}(\log a_K)^b$ and solve for $a_K$.
\end{proof}

\subsection{Popular recurrence and difference sets}\label{sec:combinatorial}

For $B\subseteq\N$, let $\underline d(B)=\liminf_{K\to\infty}|B\cap\{1,\ldots,K\}|/K$ be its lower density. For $E\subseteq\Z$, write
\[
 d^*(E)=\limsup_{L\to\infty}\sup_{u\in\Z}
             \frac{|E\cap[u,u+L-1]|}{L}
\]
for its upper Banach density. We use $E-r=\{n\in\Z:n+r\in E\}$.

\begin{proposition}[Popular recurrence]\label{prop:popularrecurrence}
Fix a selector realization in the probability-one event of \Cref{thm:universal}. For a probability-preserving system $(X,\mathcal A,\mu,T)$ and a measurable set $A$ of measure $\delta>0$, let $\mathcal I_T$ denote the invariant $\sigma$-algebra. Then
\begin{equation}\label{eq:correlationmean}
 \lim_{K\to\infty}\frac1K\sum_{k=1}^K\mu(A\cap T^{-a_k}A)
 =\int_X \big(\mathbb E_\mu(\mathbf 1_A\mid\mathcal I_T)\big)^2\,d\mu
 \geq\delta^2.
\end{equation}
Consequently
\begin{equation}\label{eq:popularrecurrence}
 \underline d\big(\{k:\mu(A\cap T^{-a_k}A)\geq\delta^2/2\}\big)
 \geq \frac{\delta}{2-\delta}.
\end{equation}
Here $T^{-a_k}A$ denotes the preimage of $A$ under $T^{a_k}$.
\end{proposition}

\begin{proof}
Apply \Cref{thm:universal} to $\mathbf 1_A$ at frequency zero. By Birkhoff's theorem the limit is $F=\mathbb E_\mu(\mathbf 1_A\mid\mathcal I_T)$. Multiplying the averages by $\mathbf 1_A$ and integrating, dominated convergence gives
\[
 \lim_{K\to\infty}\frac1K\sum_{k=1}^K\mu(A\cap T^{-a_k}A)
   =\int_X\mathbf 1_A F\,d\mu=\int_X F^2\,d\mu.
\]
Since $\int_X F\,d\mu=\delta$, Cauchy--Schwarz gives the last inequality in \eqref{eq:correlationmean}.

Put $c_k=\mu(A\cap T^{-a_k}A)$ and $B=\{k:c_k\geq\delta^2/2\}$. The bound $c_k\leq\delta$ gives
\[
 \frac1K\sum_{k=1}^Kc_k
 \leq\frac{\delta^2}{2}
 +\left(\delta-\frac{\delta^2}{2}\right)\frac{|B\cap[1,K]|}{K}.
\]
Taking the lower limit and using \eqref{eq:correlationmean} gives \eqref{eq:popularrecurrence}.
\end{proof}

\begin{corollary}[Popular differences]\label{cor:popular-differences}
On the event in \Cref{thm:universal}, every $E\subseteq\Z$ with $d=d^*(E)>0$ satisfies
\begin{equation}\label{eq:populardifference}
 \underline d\big(\{k:d^*(E\cap(E-a_k))\geq d^2/2\}\big)
 \geq \frac{d}{2-d}.
\end{equation}
In particular, $\{k:a_k\in E-E\}$ has positive lower density.
\end{corollary}

\begin{proof}
We use the Furstenberg correspondence construction \cite{Furstenberg81}. Set $x=\mathbf 1_E\in\{0,1\}^{\Z}$, let $S$ be the left shift, and let $X$ be the orbit closure of $x$. Choose intervals $I_j$ with $|I_j|\to\infty$ and $|E\cap I_j|/|I_j|\to d$. Pass to a subsequence for which the empirical measures
\[
 \frac1{|I_j|}\sum_{n\in I_j}\delta_{S^n x}
\]
converge weakly to a probability measure $\mu$ on $X$. The limit is $S$-invariant because the fraction of boundary points of $I_j$ tends to zero. For the cylinder $A=\{y\in X:y_0=1\}$ we have $\mu(A)=d$. The cylinders $A\cap S^{-r}A$ also have continuous indicator functions. Thus for every fixed $r\geq1$,
\[
 \mu(A\cap S^{-r}A)
 =\lim_{j\to\infty}\frac{|\{n\in I_j:n,n+r\in E\}|}{|I_j|}
 \leq d^*(E\cap(E-r)).
\]
Apply \Cref{prop:popularrecurrence} to $A$ in the shift system. Every index counted in \eqref{eq:popularrecurrence} then satisfies the inequality in \eqref{eq:populardifference}. A difference with positive intersection density belongs to $E-E$, giving the final assertion.
\end{proof}

Since the selector event in \Cref{thm:universal} is independent of the system, the set $E$ in \Cref{cor:popular-differences} may be chosen after the selectors are realized.

\section{Schatten \texorpdfstring{$4$}{4} bounds and the logarithmic threshold}\label{sec:outlook}

For the finite-block operators in \eqref{eq:Tdef}, define
\begin{equation}\label{eq:Phi}
 \Phi_N(z)=\sup_{M,\vartheta}\tr\big(G_{M,\vartheta}(z)^2\big).
\end{equation}
The supremum is measurable by the same compactness argument as for $K_N$. Since the Gram matrix is Hermitian and positive semidefinite,
\[
 \tr\big(G_{M,\vartheta}(z)^2\big)
 =\sum_{x,y\in I_N}|G_{M,\vartheta}(z)(x,y)|^2
 =\|T_{M,\vartheta}(z)\|_{S_4}^4.
\]

\begin{theorem}[Uniform Schatten $4$-norm estimate]\label{thm:schatten}
Assume $p_n=(\log n)^a/\sqrt n$ for all sufficiently large $n$, with $a>0$. For every $\varepsilon>0$, on an event of probability one,
\begin{equation}\label{eq:schatten}
 \Phi_N(Y)\leq C_{\omega,\varepsilon}N^2(\log N)^{2a+\varepsilon}
\end{equation}
for all sufficiently large dyadic $N$.
\end{theorem}

\subsection{Pair counts and sampling without repeated differences}\label{sec:paircounts}

For the moment estimates in this section, we allow $p_n=n^{-1/2}\ell(n)$ for all sufficiently large $n$, with $\ell$ positive, measurable, slowly varying, eventually nondecreasing, and tending to infinity. Put $L=\log N$, $\ell_N=\ell(2N)$, and $\log_+(t)=\max\{\log t,0\}$. Then $\ell_N=N^{o(1)}$, and $p_n\leq C\ell_N n^{-1/2}$ for $n\leq2N$ when $N$ is large. This bound also absorbs any finite changes in the probabilities.

For the symmetrized variables $Z_n=\eta_n\epsilon_n$, write
\[
 S=\{n\leq2N:\eta_n=1\},\qquad
 r_S(h)=\sum_{n=1}^{2N-h}\eta_n\eta_{n+h},\qquad
 d_0(S)=\max_{1\leq h<2N}r_S(h).
\]
Thus $r_S(h)$ counts pairs in the support at distance $h$. Set $r_S(0)=0$.

\begin{lemma}[Pair-count estimates]\label{lem:paircounts}
For $1\leq h<2N$ and each fixed $q\geq1$,
\begin{align}
 \mu_h:=\mathbb E r_S(h)
   &\leq C\ell_N^2(1+\log_+(N/h)),\label{eq:muh}\\
 \|r_S(h)\|_{L^q(\mathbb P)}
   &\leq C_q\ell_N^2(1+\log_+(N/h)),\label{eq:rhq}\\
 \frac1N\sum_{h=1}^{N-1}\mathbb E r_S(h)^q
   &\leq C_q\ell_N^{2q}.\label{eq:avgpairmom}
\end{align}
With $L_0=\ell_N^2 L$, one also has
\begin{equation}\label{eq:d0tail}
 \mathbb P\big(d_0(S)>CL_0+t\big)
 \leq C N\exp\!\big(-c(L_0+t)\big)\qquad(t\geq0)
\end{equation}
for a sufficiently large constant $C$, and hence $\|d_0(S)\|_{L^q(\mathbb P)}\leq C_q L_0$.
\end{lemma}

\begin{proof}
By independence and \eqref{eq:qn}, $\mu_h\leq4\sum_{n\leq2N-h}p_np_{n+h}$. For $n\leq h$, the sum is bounded by
\[
 C\ell_N^2 h^{-1/2}\sum_{n\leq h} n^{-1/2}\leq C\ell_N^2 .
\]
For $n>h$, use $p_np_{n+h}\leq C\ell_N^2/n$ and sum up to $2N-h$. This gives \eqref{eq:muh}.

As in the proof of \Cref{prop:signed}, pairs at a fixed distance $h$ split into two matchings. Within each matching the pair indicators are independent. For a sum $B$ of independent Bernoulli variables of total mean $\nu$, one has $\|B\|_{L^q}\leq C_q(1+\nu)$, by expanding integer moments and then using monotonicity of the $L^q$ norms. Apply this to both matchings and use Minkowski's inequality. Since $\ell_N\to\infty$, the resulting bound $\|r_S(h)\|_{L^q}\leq C_q(1+\mu_h)$ implies \eqref{eq:rhq}. The averages of $(1+\log(N/h))^q$ for $1\leq h<N$ are uniformly bounded by the integral of $(1+\log(1/t))^q$ on $(0,1)$, which proves \eqref{eq:avgpairmom}.

The largest mean is at most $CL_0$ by \eqref{eq:muh}. The Chernoff bound for each matching and a union bound over $h$ give \eqref{eq:d0tail}, with adjusted constants. Since $L_0/\log N\to\infty$, integrating the tail gives the moment bound for $d_0(S)$.
\end{proof}

Set $N_0=\lceil N^{5/6}\rceil$ and $S_H=S\cap[N_0,2N]$. Independently of the selectors and signs, sample $m=\lceil L^2\rceil$ rows $X_1,\ldots,X_m$ uniformly and independently from $I_N$. Call $\mathcal{R}=(X_1,\ldots,X_m)$ good if its rows are distinct and the distances $h_{ij}=|X_i-X_j|$, $i<j$, are all distinct. A row collision has probability $1/N$. An equality of two distances for distinct unordered pairs reduces to at most two nontrivial affine equations in the sampled coordinates. Each equation has probability at most $1/N$ by conditioning on all but one coordinate with nonzero coefficient. Thus
\begin{equation}\label{eq:goodrows}
 \mathbb P_{\mathcal{R}}(\mathcal{R}\text{ is not good})\leq C m^4/N .
\end{equation}

For a good sample, let $\mathcal D_{\mathcal{R}}=\{h_{ij}:i<j\}$ and let $\Gamma_{\mathcal{R}}$ be the simple graph on $S_H$ joining distinct $u,v$ if $|u-v|\in\mathcal D_{\mathcal{R}}$. The purpose of the distinct-distance condition is that different sampled row pairs then use disjoint sets of selector edges: an unordered selector pair can have only one distance. Each sampled high-index Gram entry is a sum of sign products attached to the corresponding edges of $\Gamma_{\mathcal{R}}$. When this graph is a forest, these edge-sign products are independent, as formalized in \Cref{lem:edgesigns}. This independence is the input for the concentration estimate below.

\begin{lemma}\label{lem:forest}
For each good sample $\mathcal{R}$,
\begin{equation}\label{eq:forestprob}
 \mathbb P_S(\Gamma_{\mathcal{R}}\text{ contains a cycle}\mid \mathcal{R})
 \leq C N^{-1/4}L^8\ell_N^3.
\end{equation}
\end{lemma}

\begin{proof}
For vertices $n\geq N_0$, the inclusion probability is at most $q_*=C N^{-5/12}\ell_N$. Write $D=|\mathcal D_{\mathcal{R}}|=\binom m2$. An oriented simple cycle of length $b\geq3$ can be specified by its first vertex and the next $b-1$ signed distances. There are at most $2N(2D)^{b-1}$ such specifications, and each cycle is present with probability at most $q_*^b$. Since $2Dq_*\to0$, summing over $b$ gives
\[
 \mathbb P_S(\Gamma_{\mathcal{R}}\text{ contains a cycle}\mid \mathcal{R})
 \leq 2N\sum_{b\geq3}(2D)^{b-1}q_*^b
 \leq C N D^2 q_*^3 .
\]
The stated bound follows from $D=O(L^4)$.
\end{proof}

\begin{lemma}[Edge signs on a forest]\label{lem:edgesigns}
Conditional on a row sample and support for which $\Gamma_{\mathcal{R}}$ is a forest, the products $\epsilon_u\epsilon_v$ over its edges are independent Rademacher variables.
\end{lemma}

\begin{proof}
Choose a root in each component. The signs at the roots and the edge products determine every vertex sign by multiplication along the unique path to its root. The resulting bijection of sign configurations sends the uniform law to the uniform law, so the root signs and edge products are jointly independent.
\end{proof}

\subsection{Concentration of the sampled Gram entries}\label{sec:sampleconcentration}

For $x<y$ let $G^H_{M,\vartheta}(z)(x,y)$ be the sum in \eqref{eq:gramentry} restricted to $n\geq N_0$, including its phase prefactor. Extend by Hermitian symmetry and set the diagonal to zero. The complementary off-diagonal terms, with $n<N_0$, define $G^L_{M,\vartheta}(z)$, also with zero diagonal.

Write $G^H_{ij}$ for the entry at $(X_i,X_j)$, using cutoff and phase labels $M_i,\theta_i$ at the sampled rows. Set the entry to zero if $X_i=X_j$. With $Q=\binom m2$, define
\[
 A_{\mathcal{R}}(S)=\frac1Q\sum_{i<j}r_S(h_{ij}),\qquad
 B_{\mathcal{R}}(S)=\max_{i<j}r_S(h_{ij})
\]
and
\begin{equation}\label{eq:VR}
 V_{\mathcal{R}}(Z)=\sup_{(M_i),(\theta_i)}\frac1Q\sum_{i<j}|G^H_{ij}|^2 .
\end{equation}
The supremum allows a separate integer cutoff in $\{N,\ldots,2N\}$ and a separate phase in $\T$ at each sampled row.

\begin{lemma}[Concentration over the sampled labels]\label{lem:samplebernstein}
Fix a good $\mathcal{R}$ and a support $S$ for which $\Gamma_{\mathcal{R}}$ is a forest. Write $A=A_{\mathcal{R}}(S)$ and $B=B_{\mathcal{R}}(S)$. For each fixed $q\geq2$,
\begin{equation}\label{eq:samplemoment}
 \|V_{\mathcal{R}}(Z)\|_{L^q(\epsilon)}
 \leq C_q\left(A+\sqrt{\frac Lm AB}+\frac Lm B+\frac{B^2}{N}\right).
\end{equation}
\end{lemma}

\begin{proof}
At fixed labels, each $G^H_{ij}$ is a sum of at most $r_S(h_{ij})$ edge products with coefficients of modulus one. Distinct sampled row pairs use disjoint sets of edges because their distances are distinct. By \Cref{lem:edgesigns}, the entries with $i<j$ are independent. The subgaussian bound for Rademacher sums gives
\[
 \mathbb E_\epsilon |G^H_{ij}|^2\leq r_S(h_{ij}),
 \qquad
 \big\||G^H_{ij}|^2\big\|_{\psi_1}\leq C r_S(h_{ij}).
\]
Hence Bernstein's inequality, using $\sum_{i<j}r_S(h_{ij})=QA$ and $\sum_{i<j}r_S(h_{ij})^2\leq QAB$, yields
\begin{equation}\label{eq:bernsteinfixed}
 \mathbb P_\epsilon\left(
  \frac1Q\sum_{i<j}|G^H_{ij}|^2>
  C\left(A+\sqrt{\frac{u}{Q}AB}+\frac{u}{Q}B\right)
 \right)\leq 2e^{-u}.
\end{equation}

An $N^{-2}$-net for each phase, with all integer cutoffs, gives at most $\exp(C_0mL)$ assignments. Set $u=C_0mL+t$ in \eqref{eq:bernsteinfixed} and take the union bound. The resulting estimate is simultaneous over the net, with exceptional probability at most $2e^{-t}$. Each entry has modulus at most $B$, and differentiating in either phase gives a bound $CNB$. Rounding the phases therefore changes the average of the squared moduli by at most $CB^2/N$. Using $Q\asymp m^2$, we obtain
\[
 \mathbb P_\epsilon\left(V_{\mathcal{R}}(Z)>
 C\left(A+\sqrt{\frac{L+t}{m}AB}+
              \frac{L+t}{m}B+\frac{B^2}{N}\right)\right)\leq 2e^{-t}.
\]
Integration gives \eqref{eq:samplemoment}, since $q$ is fixed and $L\geq1$ for large $N$. In particular, the estimate controls the supremum with labels chosen after the signs are observed.
\end{proof}

\begin{lemma}\label{lem:avgpair}
For every fixed $q\geq1$,
\begin{equation}\label{eq:avgpair}
 \mathbb E_{S,\mathcal{R}} A_{\mathcal{R}}(S)^q\leq C_q\ell_N^{2q}.
\end{equation}
\end{lemma}

\begin{proof}
For two independent uniform rows one has $\mathbb P(|X_i-X_j|=h)=2(N-h)/N^2$ for $1\leq h<N$. By Jensen's inequality and \eqref{eq:avgpairmom},
\[
 \mathbb E_{S,\mathcal{R}} A_{\mathcal{R}}(S)^q
 \leq \frac1Q\sum_{i<j}\mathbb E_{S,\mathcal{R}}r_S(h_{ij})^q
 =\frac2{N^2}\sum_{h=1}^{N-1}(N-h)\mathbb E r_S(h)^q
 \leq C_q\ell_N^{2q}.
\]
\end{proof}

\subsection{From sampled entries to the Schatten bound}\label{sec:proofschatten}

Set
\[
 \mathcal U_N(Z)=\sup_{M,\vartheta}
         \frac1{N^2}\sum_{x\ne y}|G^H_{M,\vartheta}(Z)(x,y)|^2 .
\]

\begin{proposition}[Moment bound for the high-index terms]\label{prop:high}
For every fixed $q\geq2$,
\begin{equation}\label{eq:highmoment}
 \mathbb E_Z\mathcal U_N(Z)^q\leq C_q\ell_N^{2q}.
\end{equation}
\end{proposition}

\begin{proof}
For fixed $Z$ and fixed fields on $I_N$, uniform row sampling gives
\[
 \mathbb E_{\mathcal{R}}\left[\frac1Q\sum_{i<j}
          |G^H_{M,\vartheta}(Z)(X_i,X_j)|^2\right]
 =\frac1{N^2}\sum_{x\ne y}|G^H_{M,\vartheta}(Z)(x,y)|^2.
\]
The labels on $I_N$ restrict to admissible choices in \eqref{eq:VR}. Taking the supremum after the row expectation gives $\mathcal U_N(Z)\leq\mathbb E_{\mathcal{R}} V_{\mathcal{R}}(Z)$. Jensen's inequality reduces \eqref{eq:highmoment} to the bound $\mathbb E_{Z,\mathcal{R}}V_{\mathcal{R}}(Z)^q\leq C_q\ell_N^{2q}$.

On the event that $\mathcal{R}$ is good, $\Gamma_{\mathcal{R}}$ is a forest, and $d_0(S)\leq C\ell_N^2 L$, use \Cref{lem:samplebernstein} with $B\leq C\ell_N^2L$. Since $m\asymp L^2$ and $\ell_N=N^{o(1)}$, the last two terms in \eqref{eq:samplemoment} are $O(\ell_N^2)$, and
\[
 \sqrt{\frac Lm AB}\leq C\ell_N\sqrt A
 \leq C(A+\ell_N^2).
\]
The desired moment bound on this event follows from \Cref{lem:avgpair}.

By \eqref{eq:goodrows}, \eqref{eq:forestprob}, and \eqref{eq:d0tail}, the complementary event has probability $O(N^{-1/5})$ for large $N$. Here we use $\ell_N=N^{o(1)}$ and $\ell_N\to\infty$. On every row sample, $V_{\mathcal{R}}(Z)\leq d_0(S)^2$. By Cauchy--Schwarz and the moment estimate for $d_0(S)$ in \Cref{lem:paircounts}, the contribution on the complementary event is at most
\[
 C_q(\ell_N^2L)^{2q}N^{-1/10}=o(\ell_N^{2q}).
\]
This proves \eqref{eq:highmoment}.
\end{proof}

It remains to bound the off-diagonal terms with $n<N_0$ and the diagonal. Write $s_L=|S\cap[1,N_0)|$, $s_*=|S|$, and let
\[
 r_L(h)=\sum_{\substack{1\leq n<N_0\\ n+h\leq2N}}\eta_n\eta_{n+h}.
\]
Since $\sum_h r_L(h)\leq s_Ls_*$ and $r_L(h)\leq d_0(S)$, counting row pairs at each distance gives
\[
 \frac1{N^2}\sum_{x\ne y}|G^L_{M,\vartheta}(Z)(x,y)|^2
 \leq\frac2N\sum_h r_L(h)^2
 \leq\frac{2d_0(S)s_Ls_*}{N}.
\]
The diagonal contributes at most $s_*^2/N$ to the normalized squared Frobenius norm. The Bernoulli moment bound and $p_n\leq C\ell_N n^{-1/2}$ give
\[
 \|s_L\|_{L^q}\leq C_qN^{5/12}\ell_N,\qquad
 \|s_*\|_{L^q}\leq C_qN^{1/2}\ell_N.
\]
H\"older's inequality and \Cref{lem:paircounts} yield
\[
 \left\|\frac{d_0(S)s_Ls_*}{N}\right\|_{L^q}
 \leq C_q N^{-1/12}\ell_N^4L\leq C_q\ell_N^2,
 \qquad
 \left\|\frac{s_*^2}{N}\right\|_{L^q}\leq C_q\ell_N^2.
\]
Combining these bounds with \eqref{eq:highmoment} and $|u+v|^2\leq2|u|^2+2|v|^2$ gives $\|\Phi_N(Z)\|_{L^q}\leq C_qN^2\ell_N^2$ for $q\geq2$. Since $\Phi_N(z)=\sup_{M,\vartheta}\|T_{M,\vartheta}(z)\|_{S_4}^4$, the function $z\mapsto\Phi_N(z)^q$ is convex. Symmetrization by \eqref{eq:symmetrize} gives
\begin{equation}\label{eq:momentPhi}
 \big(\mathbb E\Phi_N(Y)^q\big)^{1/q}\leq C_qN^2\ell_N^2
 \qquad(q\geq2).
\end{equation}

\begin{proof}[Proof of \Cref{thm:schatten}]
For \eqref{eq:pn} with $a>0$, one has $\ell_N\asymp(\log N)^a$. Choose $q\geq2$ with $q\varepsilon>1$. Markov's inequality and \eqref{eq:momentPhi} give
\[
 \mathbb P\big(\Phi_N(Y)>N^2(\log N)^{2a+\varepsilon}\big)
 \leq C_{a,q}(\log N)^{-q\varepsilon}.
\]
On $N=2^j$ the probabilities are summable. The Borel--Cantelli lemma proves \eqref{eq:schatten}.
\end{proof}

\subsection{The diagonal and dyadic summability}\label{sec:endpoint}

For $G=TT^*$, the estimate $\|T\|_{2\to2}^4=\|G\|_{\rm op}^2\leq\tr(G^2)$ gives $B_{N,2}(Y)^4\leq\Phi_N(Y)$. Thus \Cref{lem:transference} yields
\begin{equation}\label{eq:maximal}
 \left\|\frac{\mathcal D_N(Y;f)}{P_N}\right\|_2^2
 \leq 3\frac{\Phi_N(Y)^{1/2}}{P_N^2}\|f\|_2^2 .
\end{equation}
Under \eqref{eq:pn}, $P_N\sim2\sqrt N(\log N)^a$. By \Cref{thm:schatten}, the coefficient in \eqref{eq:maximal} is bounded almost surely by $C_{\omega,\varepsilon}(\log N)^{-a+\varepsilon/2}$ on dyadic scales. This is summable for $a>1$ and sufficiently small $\varepsilon>0$.

\begin{proposition}[A diagonal lower bound]\label{prop:fourth-lower}
Under the logarithmic law \eqref{eq:pn} with $a>0$, almost surely
\begin{equation}\label{eq:fourthlower}
 \Phi_N(Y)\geq c\,N^2(\log N)^{2a}
\end{equation}
for all sufficiently large integers $N$, with a deterministic $c>0$.
\end{proposition}

\begin{proof}
Take $M(x)=2N$ and $\vartheta(x)=0$ for every row. Each diagonal entry of the Gram matrix is $D_N=\sum_{n\leq2N}Y_n^2$, so $\Phi_N(Y)\geq ND_N^2$. The variables $Y_n^2$ are independent, with mean $p_n(1-p_n)$ and variance at most $C p_n$. The telescoping argument for \eqref{eq:SLLN} gives $\sum_{n:P_n>0}p_n/P_n^2<\infty$, so Kolmogorov's convergence theorem and Kronecker's lemma give
\[
 \frac{D_N-\mathbb E D_N}{P_{2N}}\longrightarrow 0
 \qquad\text{almost surely}.
\]
Also $\sum_{n\leq2N}p_n^2=O((\log N)^{2a+1})=o(P_{2N})$, so $\mathbb E D_N\sim P_{2N}$. Hence $ND_N^2\sim NP_{2N}^2$ almost surely, proving \eqref{eq:fourthlower}.
\end{proof}

In particular, the power $(\log N)^{2a}$ in the Schatten bound is necessary. At $a=1$, \eqref{eq:fourthlower} gives
\[
 \frac{\Phi_{2^j}(Y)^{1/2}}{P_{2^j}^2}\geq \frac{c'}j
\]
for all sufficiently large $j$ almost surely. This is the obstruction to summing the trace bound in \eqref{eq:maximal}. The mixed-norm estimate in \Cref{prop:signed} controls a different norm and gives the summability needed in Section~\ref{sec:mainproof}.

For the slowly varying square-root laws of Section~\ref{sec:paircounts}, \eqref{eq:regvar-mean} and \eqref{eq:momentPhi} give
\[
 \frac{\mathbb E[\Phi_N(Y)^{1/2}]}{P_N^2}\leq \frac{C}{\ell(N)}.
\] If $\sum_j1/\ell(2^j)<\infty$, Tonelli's theorem makes the trace coefficients summable on a single selector event. Then \eqref{eq:maximal} implies $P_N^{-1}\mathcal D_N(Y;f)\to0$ almost everywhere along dyadic $N$ for each system and $f$. Since $\mathcal D_N$ includes all cutoffs between $N$ and $2N$, this yields \eqref{eq:centeredvanish}. For eventually nonincreasing probabilities, \Cref{cor:weightedWW} and \eqref{eq:SLLN} then give the conclusion of \Cref{thm:universal}.

\section{Higher trace moments}\label{sec:highercycles}

We return to the logarithmic law \eqref{eq:pn} with $a>0$. Assume $\mathcal{R}$ is good and $\Gamma_{\mathcal{R}}$ is a forest. Choose the cutoff and phase labels as functions of $(\mathcal{R},S)$, so that conditional on $(\mathcal{R},S)$ the labels are fixed before the signs are drawn. For $i<j$ set
\[
 W_{ij}=G^H_{ij},\qquad W_{ji}=\overline{W_{ij}},\qquad
 r_{ij}=r_S(h_{ij}),
\]
and set $W_{ii}=0$. For the unordered row edge $e=\{i,j\}$, write $r_e=r_{ij}$ when $i<j$.

\begin{lemma}[Parity of closed walks]\label{lem:cycle-rule}
Let $\gamma=(i_1,\ldots,i_b,i_{b+1})$ be a closed walk of length $b\geq2$, with $i_{b+1}=i_1$ and $i_t\ne i_{t+1}$. Denote by $E(\gamma)$ its unordered edge set and by $m_e(\gamma)$ the multiplicity of $e$. Conditional on $(\mathcal{R},S)$ and with the labels fixed as above, the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The entries $(W_{ij})_{i<j}$ are independent, symmetric about zero, and satisfy $\|W_{ij}\|_{\psi_2}\leq C\sqrt{r_{ij}}$.
\item The conditional expectation of $\prod_{t=1}^b W_{i_ti_{t+1}}$ vanishes if an edge has odd multiplicity. If all multiplicities are even, then
\[
 \left|\mathbb E_\epsilon\prod_{t=1}^b W_{i_ti_{t+1}}\right|
 \leq C_b\prod_{e\in E(\gamma)}r_e^{m_e(\gamma)/2}.
\]
\item A walk with all edge multiplicities even has even length and at most $b/2+1$ vertices. If $b=2s$ and the walk has $s+1$ vertices, its underlying graph is a tree and each edge is traversed twice.
\end{enumerate}
\end{lemma}

\begin{proof}
By \Cref{lem:edgesigns}, the sign products on the selector edges are independent Rademacher variables. Each $W_{ij}$ is a sum of at most $r_{ij}$ such variables with coefficients of modulus one. Distinct unordered row edges use disjoint sets of selector edges because their distances are distinct. This gives the independence, symmetry, and subgaussian bound in (i).

In the walk product, each edge $e$ contributes a mixed moment $\mathbb E_\epsilon(W_{ij}^{u_e}\overline{W_{ij}}^{v_e})$, with $i<j$ and $u_e+v_e=m_e(\gamma)$. It vanishes for odd $m_e(\gamma)$ by symmetry. For even $m_e(\gamma)$ its absolute value is bounded by $\mathbb E_\epsilon|W_{ij}|^{m_e(\gamma)}\leq C_{m_e(\gamma)} r_e^{m_e(\gamma)/2}$. Multiplying over independent edges proves (ii).

For (iii), even edge multiplicities imply at most $b/2$ distinct edges. The graph traced by the walk is connected, so it has at most $b/2+1$ vertices. Equality requires exactly $s$ edges with multiplicity two and $s+1$ vertices, which gives a tree.
\end{proof}

\begin{lemma}[Products of pair counts]\label{lem:weighted-cycle}
Let $H=(V,E)$ be a fixed connected simple graph with at least one edge, and let $k_e$ be a positive integer for each edge $e$. Take $(X_v)_{v\in V}$ independently and uniformly in $I_N$, independently of $S$. Then
\[
 \mathbb E_{S,X}\prod_{e=\{u,v\}\in E}r_S(|X_u-X_v|)^{k_e}
 \leq C_{a,H,(k_e)}(\log N)^{2a\sum_e k_e}.
\]
\end{lemma}

\begin{proof}
For every edge $e=\{u,v\}$ and each fixed $b\geq1$, the difference distribution and \eqref{eq:avgpairmom} give
\[
 \mathbb E_{S,X}r_S(|X_u-X_v|)^b
 \leq \frac2N\sum_{h=1}^{N-1}\mathbb E_S r_S(h)^b
 \leq C_{a,b}(\log N)^{2ab}.
\]
Apply H\"older's inequality to the product over $E$ with exponent $|E|$ for each factor. This permits dependencies among the distances.
\end{proof}

\begin{corollary}[Trace moments and Catalan patterns]\label{cor:sampled-cycles}
Set $H_{\mathcal{R}}=(W_{ij})_{i,j=1}^m$ when $\mathcal{R}$ is good and $\Gamma_{\mathcal{R}}$ is a forest, and $H_{\mathcal{R}}=0$ otherwise. By the definition $W_{ji}=\overline{W_{ij}}$, the matrix $H_{\mathcal{R}}$ is Hermitian; hence $\tr(H_{\mathcal{R}}^{2s})$ is real and nonnegative. For every integer $s\geq1$ and every assignment of labels as functions of $(\mathcal{R},S)$,
\[
 \mathbb E_{S,\mathcal{R},\epsilon}
 \left[\mathbf 1_{\{\mathcal{R}\ {\rm good},\,\Gamma_{\mathcal{R}}\ {\rm forest}\}}
       \tr(H_{\mathcal{R}}^{2s})\right]
 \leq C_{a,s}m^{s+1}(\log N)^{2as}.
\]
The constant is independent of the assignment. Among the equality patterns permitted by the parity rule in the trace expansion, those with $s+1$ distinct row vertices are the contour walks of rooted plane trees with $s$ edges. There are $\frac1{s+1}\binom{2s}{s}$ such patterns.
\end{corollary}

\begin{proof}
Expand
\[
 \tr(H_{\mathcal{R}}^{2s})=\sum_{i_1,\ldots,i_{2s}=1}^m
      \prod_{t=1}^{2s}W_{i_ti_{t+1}},\qquad i_{2s+1}=i_1.
\]
Terms with consecutive equal row indices vanish. Group the remaining walks by the partition of $\{1,\ldots,2s\}$ defined by equality of the indices. There are finitely many partitions for fixed $s$. On the good row and forest event, \Cref{lem:cycle-rule} reduces the sum to partitions with even multiplicities and at most $s+1$ blocks. For a partition with $v$ blocks there are $(m)_v$ injective assignments of those blocks to row labels. By \Cref{lem:weighted-cycle}, the absolute conditional bound in \Cref{lem:cycle-rule} averages over $(\mathcal{R},S)$ to at most $C_{a,s}(\log N)^{2as}$ for each assignment, since the exponents $m_e(\gamma)/2$ sum to $s$. Summing over assignments and partitions gives the trace bound.

If $v=s+1$, the underlying graph is a tree and every edge is traversed once in each direction. Starting from the root $i_1$, the walk must visit the whole subtree below an edge before returning across it, because the edge can be used only twice. The order of first visits orders the children at every vertex and gives the contour traversal of a rooted plane tree. Conversely, such a traversal determines the equality pattern. The bijection between rooted plane trees with $s$ edges and Dyck paths of length $2s$ gives the Catalan count.
\end{proof}

The trace bound holds for each label assignment fixed conditional on $(\mathcal{R},S)$. A bound for $\mathbb E_\epsilon[\sup_{M,\vartheta}\tr(H_{\mathcal{R}}^{2s})]$ would also have to account for choices that depend on the signs. For the full Gram matrix at $a=1$, the diagonal scale suggests asking whether, for even integers $r>2$ and every $\varepsilon>0$,
\begin{equation}\label{eq:higherschatten-target}
 \sup_{M,\vartheta}\tr\big(G_{M,\vartheta}(Y)^r\big)
 \leq C_{\omega,\varepsilon,r}
 N^{1+r/2}(\log N)^{r+\varepsilon}
\end{equation}
almost surely for all sufficiently large dyadic $N$. Taking the $r$th root and dividing by $P_N^2$ would give a squared normalized $\ell^2$ operator bound of order $N^{-1/2+1/r}(\log N)^{-1+\varepsilon/r}$. The parity rule describes the fixed-label terms in this problem. The supremum in \eqref{eq:higherschatten-target} requires control of sign-dependent label choices.

\section*{Declaration on the use of AI tools}
ChatGPT assisted with drafting, language editing, and \LaTeX{} preparation. The author
independently reviewed and edited the content and takes full responsibility for this paper, including the mathematical statements, proofs, and references.


\begin{thebibliography}{10}
\footnotesize
\setlength{\itemsep}{0pt}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}

\bibitem{Bourgain88} J. Bourgain, \emph{On the maximal ergodic theorem for certain subsets of the integers}, Israel J. Math. \textbf{61} (1988), no. 1, 39--72.

\bibitem{KZ17} B. Krause and P. Zorin-Kranich, \emph{A uniform random pointwise ergodic theorem}, arXiv:1708.05022, 2017. \url{https://arxiv.org/abs/1708.05022}.

\bibitem{KL18} B. Krause and M. T. Lacey, \emph{Sparse bounds for random discrete Carleson theorems}, in \emph{50 Years with Hardy Spaces}, Oper. Theory Adv. Appl. \textbf{261}, Birkh\"auser, 2018, 317--332. \url{https://arxiv.org/abs/1609.08701}.

\bibitem{LaVictoire09} P. LaVictoire, \emph{An $L^1$ ergodic theorem for sparse random subsequences}, Math. Res. Lett. \textbf{16} (2009), no. 5, 849--859.

\bibitem{BCK26} W. Burstein, L. Catani, and B. Krause, \emph{Pointwise convergence of random ergodic averages at the $L^1$ endpoint}, arXiv:2610.04106, 2026. \url{https://arxiv.org/abs/2610.04106}.

\bibitem{WW41} N. Wiener and A. Wintner, \emph{Harmonic analysis and ergodic theory}, Amer. J. Math. \textbf{63} (1941), no. 2, 415--426.

\bibitem{EFHN15} T. Eisner, B. Farkas, M. Haase, and R. Nagel, \emph{Operator Theoretic Aspects of Ergodic Theory}, Graduate Texts in Mathematics, vol. 272, Springer, Cham, 2015.

\bibitem{Furstenberg81} H. Furstenberg, \emph{Recurrence in Ergodic Theory and Combinatorial Number Theory}, Princeton University Press, Princeton, NJ, 1981.

\bibitem{RV13} M. Rudelson and R. Vershynin, \emph{Hanson--Wright inequality and sub-gaussian concentration}, Electron. Commun. Probab. \textbf{18} (2013), no. 82, 1--9.

\bibitem{BGT87} N. H. Bingham, C. M. Goldie, and J. L. Teugels, \emph{Regular Variation}, Encyclopedia of Mathematics and its Applications, vol. 27, Cambridge University Press, Cambridge, 1987.
\end{thebibliography}
\end{document}